\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Conflict-graph certificates and interval orderings in binary matroids and their relaxations},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\cB}{\mathcal B}
\newcommand{\ind}{\mathbf 1}
\newcommand{\GL}{\operatorname{GL}}
\title{Conflict-graph certificates and interval orderings\protect\\in binary matroids and their relaxations}
\author{Robert Barritz\\[3pt]{\small Prepared with substantive AI assistance}}
\date{Version 2 --- 20 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Sharp single-label basis proximity is already known for representable
matroids and, in subsequent work, for arbitrary matroids. This paper
presents finite conflict-graph and interval-order certificates underlying
a different proof in a restricted class. For every complementary pair on the entire ground set of
a simple, cosimple binary matroid of rank six or seven, the additive
conflict graph at the distinguished basis has chromatic number at least
the rank. Complete matrix-orbit qualifications provide interval-exchange
orderings for most pairs and explicit chromatic certificates for the
exceptions. A second qualification supplies both oriented interval
orderings for the specified complementary circuit-hyperplane relaxation
pairs. These results yield a computer-assisted proof of the previously
known proximity conclusions for at most six forbidden sums in binary
matroids and their circuit-hyperplane relaxations. The contributions
are the structural classifications and their checkable certificates,
rather than new proximity existence bounds.
\end{abstract}

\noindent\textbf{Assurance status.}
The structural results are provisional computer-assisted claims: written
reductions and complete finite certificates support them, but independent
human-specialist proof assessment and full proof-assistant verification
remain missing. Earlier AI proof audits and full finite replays are
retained at their checked scope. This revision has fresh affected-source,
artifact and small-regression checks; they do not constitute a new full
finite replay or human mathematical examination.

\section{Introduction and statement}

Let $M$ be a finite matroid, $\Gamma$ an abelian group written additively,
and $\psi:E(M)\to\Gamma$. For $X\subseteq E(M)$ put
$\psi(X)=\sum_{e\in X}\psi(e)$. A basis $X$ is $F$-avoiding if
$\psi(X)\notin F$. The distance between bases is
$d(X,Y)=|X\setminus Y|=|Y\setminus X|$.
The proximity problem asks whether the existence of an avoiding basis
implies that one lies within $|F|$ exchanges of any specified basis.
This existence statement is now known in full generality: set all costs
to zero in Liu--Oki--Xu's Theorem~1~\cite{LiuOkiXu2026}. Earlier,
Chen's Theorem~1.1~\cite{Chen2026}, with one label constraint, established
it for every representable matroid over any field. Bhardwaj gives a
different proof of that representable case~\cite{Bhardwaj2026}. The number of forbidden \emph{basis sums} is the parameter
here; we impose no bound on the number of distinct element labels.

For a matroid $M$ and a collection $\mathcal S$ of its circuit-hyperplanes,
let $R(M,\mathcal S)$ have bases $\cB(M)\cup\mathcal S$. Successive
circuit-hyperplane relaxations define this matroid, independently of their
order; a proof of the relevant rank and minor facts appears below.

\par\smallskip
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Previously known proximity conclusion]\label{thm:main}
Let $N=R(M,\mathcal S)$, where $M$ is any finite binary matroid and
$\mathcal S$ is any collection of its circuit-hyperplanes, possibly empty.
Let $\psi:E(N)\to\Gamma$ label its elements in any abelian group. If
$F\subseteq\Gamma$ has $|F|\leq6$ and an $F$-avoiding basis exists, then
for every basis $A$ of $N$ there is an $F$-avoiding basis $B$ satisfying
\[
                    |A\setminus B|\leq |F|.
\]
\end{theorem}
\end{minipage}
\par\smallskip

The rank, ground-set size and number of relaxed circuit-hyperplanes are
unrestricted. The proximity assertion is included as an application of
the certificate method, not as a new existence result. Chen's theorem
already covers its binary special case; the zero-cost specialization of
Liu--Oki--Xu covers the entire stated relaxation class.

The following already-known consequence is recorded to describe the
range of the certificate proof. Its large-$|F|$ case is elementary.
\begin{corollary}\label{cor:lowrank}
For the matroids in Theorem~\ref{thm:main}, proximity holds for every finite
$F$ if the rank or corank is at most seven.
\end{corollary}
\begin{proof}
The theorem handles $|F|\leq6$. For $|F|\geq7$, any avoiding basis has
distance at most $\min\{r(N),|E(N)|-r(N)\}\leq7$ from $A$.
\end{proof}

H\"orsch, Imolay, Mizutani, Oki and Schwarcz introduced the group-labeled
proximity problem~\cite{HIMOS2024}. Garamv\"olgyi, Mizutani, Oki, Schwarcz
and Yamaguchi proved the conjecture for $|F|\leq4$ in every matroid, and for
sparse paving matroids without a bound on $|F|$~\cite{GMOSY2025}.
We use their reduced-counterexample lemma and their four-value theorem.
Their Lemma~2.4 also supplies the SI prefix-sum/pigeonhole method,
attributed there to \cite[Remark 5.16]{HIMOS2024}. Their proof of
Theorem~4.4 already combines SI orderings for almost all small-rank
pairs with a separate treatment of exceptions. We retain that proof
architecture; the additional finite classifications, the simplicity
reduction below, and the non-prefix conflict certificates are distinguished
from these imported methods.
The additional content retained here is Proposition~\ref{prop:finite}'s
finite conflict-graph qualification, Proposition~\ref{prop:relaxedpairs}'s
oriented interval-order qualification, and their explicit certificates.
The cited proximity theorems do not, merely by their existence
conclusions, provide these classifications. This is a statement of
mathematical distinction, not a claim of cleared worldwide novelty.
Chen's original edition predates the first public edition of this paper.
No priority or independent-discovery claim is made here.

\paragraph{Mechanism.}
A failure for $k$ forbidden sums reduces to two complementary bases in
rank $k+1$, with one basis $B$ the unique avoiding basis. Every other basis
then has one of at most $k$ sums. Integer identities between basis
incidence vectors constrain which sums can coincide. We certify a graph
that these sums would properly $k$-color, and show that it requires at
least $k+1$ colors. Binary representations bound the certificate universe
without restricting the labeling group. The relaxation extension uses
minor closure and a separate complete qualification of the cases in which
a complementary basis is newly relaxed.

\section{The published reduction and simplicity}

We use the following statement as a published input, rather than as a
computation of this paper.

\begin{lemma}[Reduced counterexample, {\cite[Lemma 2.3]{GMOSY2025}}]
\label{lem:reduction}
If proximity fails for $(M,\psi,F)$ with $|F|=k$, then a minor $M'$ has
rank $k+1$ and ground set $A'\mathbin{\dot\cup}B'$, where both sets are
bases. There is a labeling into the same group and a forbidden set of
cardinality $k$ for which $B'$ is the unique avoiding basis.
\end{lemma}

The four-value input is \cite[Theorem 4.4]{GMOSY2025}: proximity holds for
$|F|\leq4$ in all matroids. Its published computer-assisted ingredient is
an imported result; the accompanying verification package does not
reconstruct that earlier SAT proof.

\begin{lemma}\label{lem:simple}
Let $k\geq1$. Suppose proximity for at most $k-1$ forbidden sums holds for all binary
matroids. In a reduced binary counterexample with $k$ forbidden sums,
the rank-$(k+1)$ matroid is simple and cosimple.
\end{lemma}
\begin{proof}
Write $E(M)=A\mathbin{\dot\cup}B$, where $B$ is uniquely avoiding, and let
$T=\{\psi(X):X\in\cB(M)\}$. Then $|T|\leq k+1$. Complementary bases
exclude loops and coloops.

Suppose $p\in B$ and $q\in A$ are parallel; a parallel pair necessarily
lies on opposite sides. In $L=(M/p)\setminus q$ the disjoint sets
$B_0=B\setminus p$ and $A_0=A\setminus q$ are rank-$k$ bases:
replace $q$ by the parallel element $p$ in $A$ and then contract $p$.
Every basis
$X$ of $L$ lifts to both $X\cup p$ and $X\cup q$. Let
$S=\{\psi(X):X\in\cB(L)\}$. Both translates $\psi(p)+S$ and $\psi(q)+S$
are contained in $T$. The first contains $\psi(B)$; the second does not,
since any basis containing $q$ differs from $B$. Equal finite cardinalities
therefore imply $|S|+1\leq|T|\leq k+1$.

Also $B_0$ uniquely realizes its sum, since a second realization lifts
using $p$ to a second basis with sum $\psi(B)$. Consequently
$F_0=S\setminus\{\psi(B_0)\}$ has size at most $k-1$, and $B_0$ is its
unique avoiding basis. But $d(A_0,B_0)=k>|F_0|$, contradicting the
inductive hypothesis for at most $k-1$ forbidden sums.

Apply the same argument in the binary dual. Complementation sends
avoiding bases to avoiding bases for the forbidden set
$\psi(E(M))-F$, preserving cardinality and basis distance. A series pair
would be a parallel pair in the dual, which also has rank $k+1$.
Here the unique avoiding basis of $M^*$ is $A=E\setminus B$;
interchanging the names of the two complementary sides gives exactly
the preceding parallel-pair argument.
\end{proof}

\section{Additive conflict certificates}

For a fixed basis $B$, define a graph $G_B$ whose vertices are the other
bases. Distinct $X,Y$ are adjacent when a basis $Z\neq B$ witnesses either
\begin{equation}\label{eq:conflict}
 \ind_B+\ind_X-\ind_Y=\ind_Z
 \quad\hbox{or}\quad
 \ind_B+\ind_Y-\ind_X=\ind_Z.
\end{equation}
These are equalities of integer incidence vectors, not binary vectors.

\begin{lemma}\label{lem:color}
If $B$ is the unique $F$-avoiding basis, then $G_B$ is $|F|$-colorable.
\end{lemma}
\begin{proof}
Color $X\neq B$ by $\psi(X)\in F$. If adjacent endpoints have equal
sums, applying the group labels to~\eqref{eq:conflict} gives
$\psi(Z)=\psi(B)$, contradicting uniqueness. Integer identities can be
evaluated in every abelian group, including groups with torsion.
\end{proof}

For complementary bases $A,B$ of rank $r$, a \emph{source-$B$ SI-ordering}
consists of orderings $a_1,\ldots,a_r$ of $A$ and $b_1,\ldots,b_r$ of $B$
such that every nonempty contiguous interval exchange
\[
 I_{i,j}=(B\setminus\{b_i,\ldots,b_j\})\cup\{a_i,\ldots,a_j\},
                 \qquad 1\leq i\leq j\leq r,
\]
is a basis. This is the interval-exchange notion of subsequence-interchangeably
base orderable (SIBO) matroids used in
\cite[Section 2]{GMOSY2025}, following \cite[Remark 5.16]{HIMOS2024}.
It does not require every matched subset to exchange.

\begin{lemma}\label{lem:prefix}
A source-$B$ SI-ordering supplies a clique of order $r$ in $G_B$.
\end{lemma}
\begin{proof}
This is the incidence-vector formulation of the prefix argument in
\cite[Lemma 2.4]{GMOSY2025}. Its nonempty prefix exchanges $X_j=I_{1,j}$, $1\leq j\leq r$, are distinct
bases other than $B$. If $i<j$, then
$\ind_B+\ind_{X_j}-\ind_{X_i}=\ind_{I_{i+1,j}}$.
The witness is a nonempty exchange and is therefore different from $B$.
\end{proof}

Three certificate forms suffice. An SI-ordering supplies this clique.
A clique of order $s$ joined to an odd cycle requires $s+3$ colors; the
certificate lists bases and an integer witness for each required edge.
Finally, a coloring-refutation tree certifies that a specified finite
subgraph has no proper coloring with $k$ colors. Each node selects an
uncolored vertex and has exactly one child for every legal previously
used color, and one for a new color if fewer than $k$ colors have been
used. Unused names are interchangeable. A leaf is accepted only when
the selected vertex has no legal color. Induction on the finite tree
excludes every coloring. No incomplete search tree is a refutation.

\section{Finite binary qualifications}\label{sec:finite}

Normalize the starting basis to $I_r$, so the representation is
$[I_r\mid D]$ and the distinguished basis $B$ consists of the $D$ columns.
For a simple, cosimple complementary pair, $D$ is invertible and has no
unit column or unit row. Conversely these conditions make the represented
pair simple and cosimple. Indeed invertibility already excludes zero and
repeated columns and rows, and $[D^T\mid I_r]$ represents the binary dual.
We treat the $D$ columns as an unordered set and quotient by coordinate
permutations. This preserves the distinguished sides; coverage never
uses an unverified swap of $A$ and $B$. The domain includes every
ordered complementary pair: reversing the distinguished sides replaces
$[I\mid D]$ by $[I\mid D^{-1}]$ after normalization, which is another
member of the same enumerated domain.

\begin{proposition}[Finite conflict qualification]\label{prop:finite}
For $r\in\{6,7\}$ and every complementary pair in a simple, cosimple binary
rank-$r$ matroid on $2r$ elements, $\chi(G_B)\geq r$.
\end{proposition}

This proposition is the principal computer-assisted component. Its full
finite domain, coverage proof and certificate predicates are specified
here. The attached certificate archive and two separately organized
rank-seven checkers instantiate those predicates. The supplement's
\texttt{report/FINITE\_INPUTS.json} lists every load-bearing data file,
its exact SHA-256 hash and its frozen path; it also identifies the
historical data-format conventions. The complete input bytes are bundled.

\subsection{Rank six}
There are $57$ nonzero nonunit binary columns and
$\binom{57}{6}=36,288,252$ unordered six-column subsets. For every stored
representative the checker forms its complete $S_6$ orbit, rejects
duplicate orbit minima, and recomputes rank and row weights. The disjoint
orbit sizes sum to the entire subset universe. Thus rejected singular and
unit-row cases, as well as the eligible cases, have complete coverage.

\begin{center}
\begin{tabular}{lr}
\toprule
Rank-six orbit type & Number\\
\midrule
Singular & 42,178\\
Invertible with a unit row & 8,423\\
Eligible & 15,104\\
All orbits & 65,705\\
\bottomrule
\end{tabular}
\end{center}

The eligible orbits contain $9,616,734$ column sets. Of their $15,104$
representatives, $15,102$ have checked SI-orderings, giving $317,142$
interval tests. The remaining column tuples are
\[
 (3,13,21,42,52,56),\qquad (3,13,22,42,52,56),
\]
where bit $i$ is coordinate $i$. Each has a particularly small conflict
certificate: a triangle joined to a five-cycle, with eight basis vertices
and $23$ required edges. The triangle uses three colors, and the adjacent
odd cycle requires three different colors, so this subgraph requires six.

For an explicit presentation, number the elements of $[I_6\mid D]$ from
$0$ through $11$ and encode a subset by the integer whose corresponding
bits are one. The root basis is $B=4032$. In the listed cycle order, the
two certificates are:
\begin{center}
\begin{tabular}{lll}
\toprule
Case & Triangle basis masks & Five-cycle basis masks\\
\midrule
First tuple & $190,438,934$ & $63,2016,1956,3972,2950$\\
Second tuple & $315,427,2474$ & $63,3528,2506,3010,2978$\\
\bottomrule
\end{tabular}
\end{center}
All eight vertices and every edge witness are bases. For example, the
first triangle edge has the integer incidence identity
$\ind_{4032}+\ind_{190}-\ind_{438}=\ind_{3784}$; the subscripts are
subset masks, not scalars being added. The exact certificate file supplies
all $46$ edge identities across the two graphs. A small separately written
checker reconstructs basis ranks and checks these identities without using
the stored inverses or coloring-refutation trees. The older $27$- and
$13$-vertex certificates, with $171$ identities and $40$ refutation nodes
in total, remain redundant evidence under their own counts. Positive
certificates, rather than an unsuccessful SI search, discharge both cases.

\subsection{Rank-seven coverage by exact counting}
Let $E(n)$ count invertible $n\times n$ binary matrices without a unit row
or column, and put $g(m)=|\GL(m,2)|$, with $g(0)=1$. The following formula
allows coverage to be established from eligible representatives alone:
\begin{equation}\label{eq:count}
 E(n)=\sum_{\substack{a,b,t\geq0\\a+b+t\leq n}}
 (-1)^{a+b}\frac{(n!)^2}{a!b!t!(m!)^2}
             2^{m(a+b)+ab}g(m),\qquad m=n-a-b-t.
\end{equation}

\begin{proof}[Proof of the counting formula]
Use inclusion--exclusion on the events that a specified row or column
has weight one, within the set of invertible matrices. Selected unit
rows have distinct pivot columns, and selected unit columns have distinct
pivot rows. Let $t$ be the number of isolated pivots where a selected row
and selected column meet. Let $a$ and $b$ be the remaining selected
rows and columns. Choosing the selected indices and compatible pivots
gives $(n!)^2/(a!b!t!(m!)^2)$ placements. This also follows by multiplying
\[
 \binom n{a+t}\binom n{b+t}\binom{a+t}t\binom{b+t}t t!
                 (n-b-t)_a(n-a-t)_b,
\]
where $(x)_j=x!/(x-j)!$. Expanding along the forced pivots leaves an
invertible $m\times m$ core. The unselected-row/unselected-column block
has $(m+b)(m+a)$ entries; outside that core its $m(a+b)+ab$ entries
are free. The sign is $(-1)^{a+b+2t}=(-1)^{a+b}$, proving the formula.
\end{proof}

It gives $E(6)/6!=9,616,734$ and
$E(7)/7!=15,675,909,941$. Division by $n!$ is valid because invertible
matrices have distinct columns, so the column-permutation action is free.
The rank-seven column pool has size $120$, and its unfiltered subset
universe has $\binom{120}{7}=59,487,568,920$ members.

For each eligible representative, order rows by nondecreasing weight,
then minimize the sorted column tuple over permutations inside equal-weight
row blocks. This is a complete canonical key: every coordinate orbit has
such a row order. More explicitly, if $\pi$ permutes coordinates and
$P(D)$ sorts row weights, then the row orders $P(\pi D)\pi$ and
$P(D)$ differ only within equal-weight blocks. Minimizing over those
blocks therefore gives the same key. Every stabilizer preserves row weights, so the same
restricted actions compute its full size. Orbit--stabilizer gives
$7!/|\operatorname{Stab}(D)|$. The checker requires distinct canonical
representatives and an orbit-size sum of $15,675,909,941$.
Containment, disjointness and equality with the independently derived total
prove coverage. A search budget or the discovery program's progress log
plays no role in this argument.

\begin{center}
\begin{tabular}{lr}
\toprule
Rank-seven verified object & Number\\
\midrule
Eligible coordinate orbits & 3,282,183\\
SI-ordering certificates & 3,282,108\\
SI interval checks & 91,899,024\\
$K_4$ joined to an odd cycle & 60\\
Six-color refutation trees & 15\\
Integer identities in the graph certificates & 5,207\\
Refutation-tree nodes & 668\\
Unresolved representatives & 0\\
\bottomrule
\end{tabular}
\end{center}

Each basis predicate is checked by binary elimination. Every graph identity
is checked coordinate by coordinate in the integers. Every SI certificate
contains full permutations of the two sides and passes all $28$ intervals.
Every hard representative has a positive graph certificate. These checks
give Proposition~\ref{prop:finite}; they do not assert that every pair is SI.

\section{Binary proximity at five and six forbidden sums}

\begin{theorem}\label{thm:binary}
Theorem~\ref{thm:main} holds when $\mathcal S$ is empty.
\end{theorem}
\begin{proof}
The published theorem handles at most four sums. Suppose a binary
five-value counterexample exists. Lemma~\ref{lem:reduction} and
Lemma~\ref{lem:simple}, using the published four-value result, yield
a simple, cosimple complementary pair in rank six with a unique avoiding
basis $B$. Lemma~\ref{lem:color} gives $\chi(G_B)\leq5$, whereas
Proposition~\ref{prop:finite} gives $\chi(G_B)\geq6$.

Thus binary proximity holds at five values. For six values, repeat the
argument using this newly proved five-value result. The reduced pair
is simple and cosimple in rank seven. The same lemmas give
$\chi(G_B)\leq6$ and $\chi(G_B)\geq7$, a contradiction.
\end{proof}

This presentation incorporates the five-value proof. The six-value
theorem does not depend on a separate unpublished five-value manuscript.

\section{Circuit-hyperplane relaxations and minors}

\begin{lemma}\label{lem:rankrelax}
Relaxing a circuit-hyperplane $H$ changes the rank of exactly the subset
$H$, increasing it by one. Other circuit-hyperplanes persist and no new
circuit-hyperplanes arise. Consequently, for any collection $\mathcal S$,
\[
 r_{R(M,\mathcal S)}(X)=r_M(X)+\ind_{\{X\in\mathcal S\}}.
\]
\end{lemma}
\begin{proof}
In rank $r$, $H$ has $r$ elements, every proper subset is independent,
and every strict superset already has full rank. The only newly independent
set is $H$. A different $r$-element set, its proper subsets and its
one-element extensions retain the ranks that determine whether it is a
circuit-hyperplane. The sole exceptional set $H$ has become a basis.
Successive relaxations now give the displayed formula.
\end{proof}

\begin{lemma}\label{lem:minorrelax}
The class of circuit-hyperplane relaxations of binary matroids is closed
under duality and minors.
\end{lemma}
\begin{proof}
The complement of a circuit-hyperplane is a circuit-hyperplane in the
dual: the dual rank formula gives rank one less than the dual rank,
proper subsets are independent, and adjoining any outside element
raises rank. Basis complementation then gives
$R(M,\mathcal S)^*=R(M^*,\{E(M)\setminus H:H\in\mathcal S\})$.
For deletion, if $e$ is not a coloop of $M$, rank is unchanged on deletion,
and every relaxed $H$ avoiding $e$ remains a circuit-hyperplane of
$M\setminus e$. The rank formula gives
\[
 R(M,\mathcal S)\setminus e
       =R(M\setminus e,\{H\in\mathcal S:e\notin H\}).
\]
If $e$ is a coloop, a circuit-hyperplane must avoid it and is contained
in the hyperplane $E(M)\setminus e$. Maximality forces equality. Thus
there is at most one such set. If it is relaxed, deletion leaves that
new basis as the entire ground set, a free binary matroid; otherwise
the deletion is $M\setminus e$. Contraction follows by duality, since
binary matroids themselves are closed under duality and minors.
\end{proof}

\section{The finite new-basis qualifications}\label{sec:newbasis}

\begin{proposition}[Relaxed complementary pairs]\label{prop:relaxedpairs}
For $r\in\{6,7\}$, let a binary rank-$r$ matroid have complementary sets
$C,H$, where $C$ is a basis and $H$ is a circuit-hyperplane. In $R(M,\{H\})$,
both source orientations of this pair admit SI-orderings. In rank six,
if both complementary sets $H,J$ are circuit-hyperplanes, both orientations
admit SI-orderings in $R(M,\{H,J\})$.
\end{proposition}

This is the second load-bearing finite qualification. Here the normal forms
are much smaller than the binary old-basis qualification.

\subsection{One new complementary basis}
Normalize $C$ to $I_r$. The functional defining the hyperplane spanned by
$H$ takes value one on every identity column, since $C$ lies outside $H$.
Indeed $H$ is a flat and $C$ is disjoint from $H$, so every physical
element of $C$ lies outside its span. The functional is therefore the
all-ones functional. The $r$ columns of $H$ form an
$r$-circuit in the $(r-1)$-dimensional even-weight binary space. Conversely,
any such circuit gives this normal form: its span is the entire
even-weight space and no identity column lies there, so its closure
in the displayed ground set is exactly $H$. Thus $H$ is a hyperplane
as well as a circuit, while the identity columns remain a basis.
Its number is
\[
                         \frac{|\GL(r-1,2)|}{r!}.
\]
Indeed an ordered basis of that space extends by its sum to a circuit,
and a circuit has $r!$ ordered descriptions obtained by omitting one
element and ordering the others.

The verifier constructs complete coordinate orbits, checks the circuit
predicate and disjointness, and requires their sizes to sum to this count.
It then checks both oriented SI certificates per orbit. Each interval
must be either $H$ itself or an old binary basis; additional relaxations
can only preserve these positive witnesses.

\begin{center}
\begin{tabular}{lrrr}
\toprule
Case & Normal forms & Oriented SI certificates & Intervals\\
\midrule
Rank six, one new basis & 45 orbits & 90 & 1,890\\
Rank six, two new bases & 168 configurations & 336 & 7,056\\
Rank seven, one new basis & 1,102 orbits & 2,204 & 61,712\\
\bottomrule
\end{tabular}
\end{center}

The one-new-basis orbit sizes sum respectively to $13,888$ six-circuits
and $3,999,744$ seven-circuits. Orientations are checked separately;
no unproved reversal or side-swap implication is used.

\subsection{Two new complementary bases at rank six}
Choose five elements of $H$ and one of $J$ as a basis. In these coordinates
\[
 H=(1,2,4,8,16,31),\qquad
 J=(32,32+u_1,\ldots,32+u_5).
\]
Here the integers encode binary coordinate columns. To justify the parity
condition, let $\lambda$ be the nonzero functional vanishing on the
hyperplane spanned by $J$. Each of the first five coordinate vectors
belongs to $H$ and lies outside that hyperplane, so
$\lambda(e_i)=1$ for $1\leq i\leq5$, whereas $\lambda(e_6)=0$.
Every column of $J$ has sixth coordinate one, because $J$ lies outside
the hyperplane spanned by $H$. Thus the remaining columns have the
displayed form $e_6+u_i$, where $u_i\in\Ftwo^5$, and
$0=\lambda(e_6+u_i)$ says that $u_i$ has even coordinate sum.
The $u_i$ are distinct and nonzero since $J$ is a circuit. The circuit
relation for its six columns gives $\sum_i u_i=0$, while
$r(J)=5$ gives $r(\{u_1,\ldots,u_5\})=4$. Hence their unique dependence
uses all five vectors: they form a circuit in the four-dimensional
even-weight space. Conversely each such circuit
has the two required circuit-hyperplanes; that predicate is checked for
every configuration.
There are $|\GL(4,2)|/5!=168$ possibilities. Direct enumeration of all
$\binom{15}{5}=3,003$ candidate subsets checks the domain without a
symmetry assumption, and each has an SI certificate in both orientations.

\begin{lemma}\label{lem:odd}
A binary matroid of odd rank cannot have its ground set partitioned into
two circuit-hyperplanes.
\end{lemma}
\begin{proof}
If they are $H,J$, the columns of the binary circuit $H$ sum to zero.
The functional defining the hyperplane $J$ takes value one on each of
the $r$ columns of $H$. Applying it gives $0=r\pmod2$, impossible for
odd $r$.
\end{proof}

\section{Proof of the relaxation extension}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Only $k\in\{5,6\}$ remains after the published four-value theorem.
By minor closure and Lemma~\ref{lem:reduction}, a counterexample reduces
to $N=R(M,\mathcal S)$ of rank $k+1$ on complementary bases $A,B$,
with $B$ uniquely avoiding. Call a basis old if it is a basis of $M$,
and new if it belongs to $\mathcal S$.

If both are old, $B$ remains uniquely avoiding in $M$ and
$d(A,B)=k+1$, contradicting Theorem~\ref{thm:binary}. This argument
does not assume that the underlying $M$ is simple or cosimple.

If exactly one is new, Proposition~\ref{prop:relaxedpairs} supplies
a source-$B$ SI-ordering using old bases and that single relaxation.
If both are new, the rank-six part of the proposition applies when
$k=5$; when $k=6$ the rank is seven and Lemma~\ref{lem:odd} excludes
the case. Further relaxed bases do not invalidate an interval basis.

In every remaining case, Lemma~\ref{lem:prefix} supplies a clique of
order $k+1$ in $G_B$, contrary to Lemma~\ref{lem:color}.
Equivalently, the argument of \cite[Lemma 2.4]{GMOSY2025} gives
two of the $k+1$ nonempty prefixes with equal forbidden
sums, and their intervening interval has sum $\psi(B)$, contradicting
uniqueness. This concludes every old/new case.
\end{proof}

\section{Scope, further extensions, and assurance}\label{sec:assurance}

\paragraph{Scope and further directions.}
The structural contributions are Proposition~\ref{prop:finite}'s complete
rank-six and rank-seven conflict-graph qualification and
Proposition~\ref{prop:relaxedpairs}'s oriented interval-order qualification.
The proximity conclusion is already implied by the cited literature.
Extending the finite qualifications or finding conceptual proofs of them
are distinct construction problems. The paper does not settle graphic
SIBO or claim that every complementary binary pair admits an SI-ordering.

\paragraph{Research standard, status and verification.}
The structural claims remain provisional computer-assisted results,
rather than claims of independent human certification. The proof combines
the published reduced-counterexample and four-value results, the written
reductions here, and complete finite positive-certificate qualifications.
Normal-form containment, disjointness and the exact counts supply
coverage; positive certificates supply the required conclusion in each
case. Earlier full replays are retained for unchanged inputs. The present
revision has fresh source, identity and small-regression checks; these
are distinguished from the full finite qualification in the report.
No full proof-assistant verification is recorded.

The author uses the AI Assisted Mathematical Research Public Release
Standard (AIM-R), the author's own published research and verification
protocol, version 2.6~\cite{AIMR26}. The public assurance record in the
supplement maps claims to their supporting evidence and remaining gaps;
the protocol does not confer external accreditation. The exposition
follows the organization and readability guide~\cite{Readability}.

\paragraph{AI assistance and actual human assessment.}
Codex and ChatGPT (OpenAI) assisted mathematical development, programming,
writing and checking; ChatGPT supplied adversarial proof reviews of the
preceding editions. An additional author-supplied Meta AI review examined
edition~0.7. Claude (Anthropic) supplied a fresh-context proof and
exposition audit of private Revision~R2, including a reported full finite
replay and independently written checks. Those reported computations are
distinguished from fresh local executions; the R2 audit is not an
exact-file audit of the present corrections. The author directed the targets and checks and
retains responsibility for release and corrections. No qualified human
mathematical proof examination is recorded. AI review is not human peer
review. The supporting report gives the reviewed editions and their scope.

\paragraph{Tools and computational resources.}
The portable checkers use Python with exact binary elimination and integer
incidence identities. They inspect certificates rather than repeat the
discovery search. No solver, accelerator, network connection or AI service
is required for the certificate replay. The rank-seven replay is the
largest stage; a quick identity and regression check does not replace it.
Dependencies, commands and execution records are in the supplement.

\paragraph{Reproducibility and supporting material.}
The matching archive is
\path{Conflict_graph_certificates_and_interval_orderings_v2_support.zip}.
Start with \texttt{README.md}; the subordinate
\emph{Verification and Reproducibility Report} is \texttt{report/REPORT.md}.
The archive contains the exact article, its source and reading text,
the current claim ledger, and the complete frozen predecessor evidence
with its original manifest and replay programs. Its historical literature
and open-problem labels are superseded by the current correction note.
The concept record is \url{https://doi.org/10.5281/zenodo.23248501};
the preceding public edition~0.7 remains at
\url{https://doi.org/10.5281/zenodo.23284043}. The edition date identifies this manuscript;
the repository record supplies its publication date and version DOI.

\paragraph{Reuse and declarations.}
Original contributed material is dedicated under CC0 1.0 Universal;
cited third-party works retain their own rights.

\paragraph{Comments and Corrections.}
Comments, questions and suggested corrections are welcome through
\url{https://tally.so/r/XxVr7O}. Please include the edition and relevant
statement or page. Released editions are preserved and substantive
corrections are linked to the versions they affect. The dated correction
history in \texttt{CORRECTIONS.md} records the attribution repair in this
revision and the checks performed. The author is responsible for responses.

\end{document}